\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathrsfs}
\usepackage{cite}
\usepackage{url}
\usepackage[hidelinks,unicode,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Almost-linear upper bounds for halving lines and planar k-sets},pdfauthor={Qiyuan Gu},pdfkeywords={planar k-sets, halving lines, k-edges, entropy}}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{needspace}
\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{4\baselineskip}}
\usepackage{graphicx}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{question}[theorem]{Question}

\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{question}{Question}{Questions}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{question}{Question}{Questions}
\crefname{figure}{Figure}{Figures}
\crefname{section}{Section}{Sections}
\Crefname{figure}{Figure}{Figures}
\Crefname{section}{Section}{Sections}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cN}{\mathcal N}
\newcommand{\cM}{\mathcal M}
\newcommand{\cH}{\mathcal H}
\newcommand{\cD}{\mathcal D}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\cV}{\mathscr V}
\newcommand{\DKL}{D_{\mathrm{KL}}}
\newcommand{\ct}{c_{\mathrm t}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\one}{\mathbf 1}
\numberwithin{equation}{section}
\newcommand{\cX}{\mathcal X}
\newcommand{\cE}{\mathcal E}
\newcommand{\cG}{\mathcal G}

\title{Almost-linear upper bounds for halving lines\\ and planar $k$-sets}
\author{Qiyuan Gu\thanks{%
University of Chicago,
Chicago, IL, USA.
Email: \texttt{phoenix1203@uchicago.edu}.}
}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For even $n$, we prove that $n$ points in general position in the plane determine at most $n^{1+o(1)}$ halving lines. This settles a 1973 conjecture of Erd\H{o}s, Lov\'asz, Simmons and Straus. More generally, for every $\varepsilon>0$, any $n$ points in general position in the plane determine $O_\varepsilon(nk^\varepsilon)$ $k$-sets uniformly for $1\le k\le n/2$, as conjectured by Mulmuley in the planar case. The proof rests on an estimate for a line that rotates while keeping $k$ points below it. Among any $m$ intervals of slopes with pairwise disjoint interiors there is one during which at most $nm^{-1+o(1)}$ points change sides, uniformly in the point set and in $k$.
\end{abstract}

\section{Introduction}\label{sec:intro}

How many subsets of a given size can be cut off from a finite point set by a line? We consider a set $X$ of $n$ points in general position in the plane, meaning that no three are collinear. A \emph{$k$-set} of $X$ is a $k$-element subset that can be strictly separated from its complement by a line. For points in convex position the $k$-sets are precisely the sets of $k$ consecutive points in the cyclic order. Thus there are $n$ of them for each $1\le k<n$. Alon and Gy\H{o}ri~\cite[Theorem~1]{AG86} showed that for $k<n/2$ the total number of sets cut off by a line with sizes $1,\ldots,k$ is at most $kn$, the value attained in convex position. Peck~\cite{Pec85} gave another proof. For a single size, however, the number can be superlinear.

As a separating line rotates with a fixed number of points on each side, it passes through two points of $X$ whenever the set on one side changes. We call a line through two points of $X$ a \emph{$k$-edge} if one of its open halfplanes contains exactly $k$ points of $X$. When $n$ is even, the $(n/2-1)$-edges are the \emph{halving lines}, and we write $h(n)$ for their maximum number over all sets of $n$ points in general position. Simmons asked how large $h(n)$ can be, and Lov\'asz~\cite[p.~107]{Lov71} proved that $h(n)=O(n^{3/2})$. Erd\H{o}s, Lov\'asz, Simmons and Straus extended this bound to $O(n\sqrt{k+1})$ for the number of $k$-edges with $k\le(n-2)/2$~\cite[Theorem~4.3]{ELSS73}, constructed sets with $\Omega(n\log n)$ halving lines~\cite[Theorem~4.12]{ELSS73}, and proposed the following conjecture.

\begin{conjecture}[Erd\H{o}s, Lov\'asz, Simmons and Straus~{\cite[Conjecture~5.2]{ELSS73}}]\label[conjecture]{conj:ELSS}
For every $\varepsilon>0$, we have $h(n)=o(n^{1+\varepsilon})$.
\end{conjecture}

Our first result settles \Cref{conj:ELSS}.

\begin{theorem}\label{thm:main}
For even $n$, the maximum number $h(n)$ of halving lines of $n$ points in general position in the plane satisfies
\[
 h(n)=n^{1+o(1)}.
\]
\end{theorem}

For $k$-sets we obtain the planar case of Mulmuley's conjecture.

\begin{theorem}\label{thm:ksets}
For every $\varepsilon>0$, any set of $n$ points in general position in the plane determines $O_\varepsilon(nk^\varepsilon)$ $k$-sets, uniformly for $1\le k\le n/2$.
\end{theorem}

We also obtain $O_\varepsilon(n(k+1)^\varepsilon)$ $k$-edges for $0\le k\le n/2-1$ and, by the duality between points and lines, the same bound for the number of vertices of the \emph{$k$-level} of an arrangement of $n$ nonvertical lines, no two parallel and no three through a point, for $0\le k\le(n-1)/2$. Here the $k$-level is the closure of the set of points on the lines with exactly $k$ lines strictly below them. In the dual arrangement~\cite{Ede87} the point $P=(x_P,y_P)$ gives the line $z=sx_P-y_P$. The points strictly below $y=sx-a$ correspond to the lines strictly above $(s,a)$.

Both results follow from an estimate for a rotating line. We call a set of points \emph{generic} if its abscissae are distinct and the segments joining pairs of points have distinct slopes. Suppose $X$ is a generic set of $N$ points and $1\le k<N$. For $s$ distinct from the slopes determined by $X$, let $M(s)$ consist of the $k$ points $(x,y)\in X$ with largest $sx-y$. They can be separated from the others by a line of slope $s$ lying above them. For an interval $I$ of slopes, a point of $X$ is \emph{active} on $I$ if its membership in $M(s)$ is not constant for the slopes $s\in I$ at which $M(s)$ is defined. The \emph{activity} $b(I)$ of $I$ is the proportion of active points in $X$.

\begin{theorem}\label{thm:packing}
For every $\varepsilon>0$ there is a constant $C_\varepsilon$ with the following property. Let $X$ and $k$ be as above, and let $m\ge1$ be an integer. Then among any $m$ intervals of slopes with pairwise disjoint interiors there is one, $I$, with $b(I)\le C_\varepsilon m^{-1+\varepsilon}$.
\end{theorem}

For even $N$ the changes of $M(s)$ at rank $N/2$ correspond to the halving lines~\cite[p.~28]{OAI26}. Each can be isolated in an interval of activity $2/N$. Thus the packing theorem (\Cref{thm:packing}) gives the upper bound in \Cref{thm:main}. To recover the dependence on $k$ in \Cref{thm:ksets}, we also count the points that lie on different sides of the separating line at the two ends of an interval.

Pach, Steiger and Szemer\'edi~\cite[p.~110]{PSS92} improved the upper bound for $h(n)$ to $O(n^{3/2}/\log^*n)$. Dey~\cite[Theorem~3.3]{Dey98} proved the bound $O(nk^{1/3})$ for $k$-sets and hence $h(n)=O(n^{4/3})$. His proof uses the decomposition into chains studied by Agarwal, Aronov, Chan and Sharir~\cite{AACS98}. Dey orients the segments defining the $(k-1)$-edges from left to right and treats the two choices of side separately. For each side the segments can be partitioned into at most $k$ convex chains and have at most $nk$ crossings~\cite[Corollary~2.3 and proof of Theorem~3.3]{Dey98}. The bound follows from the crossing lemma of Ajtai, Chv\'atal, Newborn and Szemer\'edi~\cite{ACNS82} and Leighton~\cite[Theorem~7-6]{Lei82}. A further improvement~\cite[Theorem~1.1 and Corollary~1.3]{OAI26} gave $h(n)=O(n^{4/3-\varepsilon'})$ and $O(nk^{1/3-\varepsilon'})$ $k$-sets for an absolute $\varepsilon'>0$.

In the other direction, T\'oth~\cite[Theorems~1 and~2]{Tot01} constructed sets with $n\exp(\Omega(\sqrt{\log n}))$ halving lines for every even $n$ and sets with $n\exp(\Omega(\sqrt{\log k}))$ $k$-sets for every $1\le k\le n/2$. Nivasch~\cite{Niv08} simplified the construction for halving lines and improved the constant in the exponent.

In dimension $\ell\ge2$, Erd\H{o}s, Lov\'asz, Simmons and Straus~\cite[Section~5]{ELSS73} considered hyperplanes through $\ell$ points with a prescribed number of points on one side. Mulmuley~\cite[pp.~309--310]{Mul91} formulated his conjecture for the corresponding vertices of hyperplane arrangements. With the reference point at vertical infinity, he adds the numbers of vertices with $k-1$ hyperplanes strictly below and with $k-1$ strictly above. For $n$ points in general position in fixed dimension $\ell$, the resulting conjectural bound on the number of $k$-sets is
\[
 O_\varepsilon\bigl(n^{\lfloor\ell/2\rfloor}k^{\lceil\ell/2\rceil-1+\varepsilon}\bigr)
 \qquad(1\le k\le n/2,\ \varepsilon>0).
\]
The surveys of Wagner~\cite{Wag08} and Matou\v{s}ek~\cite[Chapter~11]{Mat02} discuss the relation between $k$-sets, spanning hyperplanes and levels.

The crossing count alone cannot improve the exponent $1/3$. Even a straight-line drawing with $O(nk)$ crossings can have $\Theta(nk^{1/3})$ edges~\cite[p.~4]{Tot25}. For a rank-$k$ matroid on $n$ elements with linearly varying weights, Dey's upper bound~\cite[Section~4.1]{Dey98} and Eppstein's lower bound~\cite[Corollary~2]{Epp98} give the same order $\Theta(nk^{1/3})$ for the maximum number of changes of a minimum-weight basis when $1\le k\le n/2$. For a uniform matroid the minimum basis consists of the $k$ lightest elements. Taking the weights to be $y-sx$ gives precisely the sets $M(s)$.

The power saving for $k$-sets relies on a bound for the number of disjoint intervals of activity at least $b_0$. This number is $o(b_0^{-4/3})$ as $b_0\to0$, uniformly in the point set and in $k$, and a recursion over scales gives the improved exponent~\cite[Theorem~2.1 and Proposition~8.1]{OAI26}. To reach the exponent $1$ we study the optimal exponent in \Cref{thm:packing} directly, using the directions of the lines that separate the points of $M(s)$ from the others.

\Needspace{9\baselineskip}
\subsection{Outline of the proof}\label{sec:outline}

Let $A(m)$ be the supremum of the minimum activity of $m$ slope intervals with disjoint interiors, with the point set and the rank allowed to vary. In \Cref{sec:prelim} we obtain $A(m)=m^{-d+o(1)}$ with $1/2\le d\le1$. If $d<1$, we construct a distribution on transpositions in a nearly extremal family for which the slope has conditional entropy at least $(1-d-o(1))\log m$ given the point leaving $M$. This uncertainty could come from many splits with one very unlikely outcome. A bound for sparse families of separating lines (\Cref{sec:sparse}) allows us to find many scales at which two separated intervals of directions both have appreciable conditional probability (\Cref{sec:directions}).

We follow the point through a sequence of parallelograms adapted to these directions. A shear makes each of them a rectangle. The question is how much information about the point comes from choosing the left or right half when we bisect the rectangle in both coordinates.

As the slope increases, each point leaving $M$ is replaced by one farther to the right. Over an interval of slopes of width $\theta$, the resulting paths, after shearing, rise by at most $\theta\rho$ in horizontal distance $\rho$. If such a path meets both halves of a rectangle of width $\rho$ cut by a horizontal midline, it stays within $\theta\rho$ of the cut while in the rectangle. We take the height much larger than $\theta\rho$. Except near the midline, a path meeting the rectangle then determines the vertical choice. The logarithmic decrease in the mass of paths is consequently at least the vertical information, up to a small error. On the other hand, the initial intervals each lose mass $m^{-d+o(1)}$, which bounds the mean logarithmic decrease by $d$ times the total information up to lower order terms. Thus the horizontal choices must supply a proportion at least $1-d-o(1)$ of the information in the subdivision (\Cref{sec:mass,sec:lower}).

For the opposite estimate, the heights $z_1,z_2$ of a random line of slope $a$ at abscissae $b_1,b_2$ satisfy
\[
 \operatorname{Cov}(a,z_1)-\operatorname{Cov}(a,z_2)=(b_1-b_2)\operatorname{Var}(a).
\]
A slope of positive variance cannot be independent of the height at two distinct abscissae. We localize this identity to short intervals of heights. For most of the relevant scales, the presence of two horizontally separated points in one rectangle would force its probability below the stopping threshold. The left--right choices then carry a vanishing proportion of the information (\Cref{sec:upper}).

The public repository \url{https://github.com/FireflySentinel/halving-lines} contains a Lean formalization of the proof.

\section{Sweeps and the packing exponent}\label{sec:prelim}

The orders of the points of a generic set by decreasing $sx-y$ form an allowable sequence~\cite{GP80,GP93}. A \emph{sweep} at rank $k$ samples the sets $M(s)=\{P:sx_P-y_P>a(s)\}$ at finitely many increasing slopes avoiding ties, with the threshold $a(s)$ between ranks $k$ and $k+1$. Successive slopes delimit its \emph{steps}. A change of $M$ in the continuous sweep is a \emph{transposition} at rank $k$. A sweep is \emph{full} if it includes all such changes, at most one per step. For $s<s'$ we call the points in $M(s)\setminus M(s')$ \emph{lost} and those in $M(s')\setminus M(s)$ \emph{gained}. Every lost $P$ and gained $Q$ satisfy
\begin{equation}\label{eq:exchange}
 x_P<x_Q,\qquad s<\frac{y_Q-y_P}{x_Q-x_P}<s'
\end{equation}
by~\cite[p.~6, before Lemma~2.4]{OAI26}.

We give the $N$ points equal masses $1/N$. On an interval $I$ of consecutive steps from $s$ to $s'$, let $A_I$ consist of the points whose membership varies at the sampled slopes, and put
\[
 b(I)=\mu(A_I),\qquad w(I)=\mu(M(s)\setminus M(s'))=\tfrac12\mu(M(s)\triangle M(s')).
\]
Disjoint intervals may share endpoints. The supremum of the least $b(I)$ over $m$ disjoint intervals, generic sets, ranks and sweeps is the $A(m)$ of \Cref{sec:outline}. Indeed, a full sweep realizes the activity of any finite family of intervals by sampling just inside their endpoints. We denote the analogous supremum for $w(I)$ by $\Psi(m)$. A point that leaves and returns contributes to $b(I)$ and is absent from the loss counted by $w(I)$ (\Cref{fig:sweep}).

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{fig_activity.pdf}
\caption{Of the six halving lines on the left, the three solid ones give the transpositions for $k=3$ on $I=[-3/2,3/2]$. The bars on the right show membership in $M(s)$, ignoring ties that leave the set unchanged. Both $P$ and $Q$ leave and return. The four filled points are active, but only $A$ is lost between the endpoints, so $b(I)=\tfrac46$ and $w(I)=\tfrac16$.}
\label{fig:sweep}
\end{figure}

Pinchasi's equal-mass construction in arrangement faces~\cite[proof of Claim~1(2)]{Pin09} allows rational masses of sum one, provided the selected mass is constant at the sampled slopes. A perturbation preserves these finitely many strict inequalities and gives genericity~\cite[Section~2]{OAI26}. For total mass other than one, activity and lost mass scale linearly.

\begin{lemma}\label[lemma]{lem:submult}
For some $d\in[1/2,1]$ we have $A(m)=m^{-d+o(1)}$ and $\Psi(m)=m^{-d+o(1)}$. For $q>1/d$ and disjoint subintervals $J$ of a sweep interval $I$,
\begin{equation}\label{eq:powers}
 \sum_J b(J)^q\le C_q b(I)^q.
\end{equation}
\end{lemma}

\begin{proof}
For $b(I)>0$, restriction to $A_I$ gives a sweep at a fixed rank, with normalized activities $b(J)/b(I)$~\cite[proof of Proposition~8.1]{OAI26}. Grouping consecutive intervals and varying the rank give the inequalities
\begin{equation}\label{eq:ranks}
 A(m\ell)\le A(m)A(\ell),\qquad \Psi(m)\le A(m)\le8\Psi(\lceil m/2\rceil).
\end{equation}
Among $m$ successive groups of $\ell$ intervals, one group spans an interval of activity at most $A(m)$. Restriction gives the first inequality. For the last, let $b>0$ be the least of the $m$ activities. We refine to a full sweep. By~\cite[Lemma~2.2]{OAI26}, at one of the ranks $k\pm\lfloor bN/4\rfloor$ at least half the intervals lose mass at least $b/8$ each.

At the endpoints in slope order, the two opposite wedges of each pair of successive separating lines have equal mass. Omitting the terms for gaps between intervals in the sum of products of these masses in~\cite[proof of Theorem~5]{Pin09} gives $\sum_j w(I_j)^2\le(1-\sum_P\mu(P)^2)/2$. Hence $\Psi(m)\le(2m)^{-1/2}$. Every generic set of $2m$ points has at least $m$ halving lines~\cite[Theorem~4.1]{ELSS73}, whence $A(m)\ge1/m$. Fekete's lemma~\cite[(6.4.2)]{Dur19} for $\log A(2^j)$ gives the exponent along powers of two. Monotonicity and \eqref{eq:ranks} give both assertions for all $m$.

For $b(I)>0$ and $1/d<q'<q$, at most $O_{q'}(u^{-q'})$ of the ratios $b(J)/b(I)$ exceed $u>0$, by restriction and $A(m)\ll_{q'}m^{-1/q'}$. The layer-cake formula~\cite[Lemma~2.2.13]{Dur19} gives \eqref{eq:powers}.
\end{proof}

To retain the dependence on the rank we use the mass lost on the whole interval. \Cref{sec:lower} will use the same estimate on groups of intervals with small loss.

\begin{lemma}\label[lemma]{lem:shallow}
For $q>1/d$, suppose $w(I)\le t$ and $J$ ranges over disjoint subintervals of $I$ with $b(J)\le t$. Then
\begin{equation}\label{eq:shallow}
 \sum_J b(J)^q\le C_q b(I)t^{q-1}.
\end{equation}
\end{lemma}

\begin{proof}
We may use equal masses $1/N$. Write $M_0$ for the initial set on $I$ and $U_0$ for its complement. As $s$ increases, $|M(s)\cap U_0|=|M_0\setminus M(s)|$ is nondecreasing~\cite[proof of Theorem~2.2]{ELSS73}, hence at most $Nw(I)$. Thus one step has activity at most $4t$. If $f_J$ is the mass of points whose first change on $I$ occurs in $J$, we claim
\begin{equation}\label{eq:first-changes}
 b(J)\le f_J+4w(I).
\end{equation}
Every previously changed point $P$ of $U_0$ active on $J$ belongs to $M$ both at some slope at or before the start of $J$ and at some slope in $J$. It ranks among the first $Nw(I)$ in $U_0$ at both slopes. A dual line $sx_Q-y_Q$ above $sx_P-y_P$ at the start of $J$ is above it at one of these slopes~\cite[p.~723, after Definition~3]{CT15}. Thus $P$ ranks among the first $2Nw(I)$ in $U_0$ at the start of $J$. The reverse order on $M_0$ gives the other $2Nw(I)$.

By \eqref{eq:powers} we need only consider $0<t<b(I)$. We cut $I$ whenever the mass of first changes since the last cut reaches $t$. Each of the at most $1+b(I)/t$ pieces has first changes of mass at most $5t$, hence activity at most $9t$ by \eqref{eq:first-changes}. Within one piece \eqref{eq:powers} gives a contribution $O_q(t^q)$, and at most one $J$ straddles each cut.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main,thm:ksets} assuming $d=1$]
Let $\tau_r(n)$ be the maximum number of transpositions at rank $r$ on a generic set of $n$ points, with $\tau_0(n)=\tau_n(n)=0$. For $1\le r<n$ put $r_*=\min(r,n-r)$. A full sweep loses mass at most $r_*/n$, and every step with a transposition has activity $2/n$. By \eqref{eq:shallow} with $q=1+\varepsilon$,
\[
 \tau_r(n)(2/n)^q\le C_q\bigl(\max(r_*,2)/n\bigr)^{q-1},
 \qquad \tau_r(n)=O_\varepsilon(nr_*^\varepsilon).
\]
After a generic perturbation, counting changes of the sets below and above a separating line as in~\cite[pp.~4, 28--29]{OAI26} gives $h(n)=\tau_{n/2}(n)$ for even $n$ and at most $\tau_k(n)+\tau_{n-k}(n)+2$ $k$-sets. Together with $h(n)\ge n/2$ this proves the two theorems. Counting the adjacent ranks gives at most $\tau_{k+1}(n)+\tau_{n-1-k}(n)$ $k$-edges and $\tau_k(n)+\tau_{k+1}(n)$ vertices of the $k$-level, both $O_\varepsilon(n(k+1)^\varepsilon)$.
\end{proof}

It remains to prove $d=1$, which by \Cref{lem:submult} gives \Cref{thm:packing}. All logarithms below have base two unless denoted by $\ln$.

\section{Sparse families of separating lines}\label{sec:sparse}

Two difficulties in the proof of the packing theorem concern very unequal scales. The slopes may cluster near a single direction, or the separating lines may pass very close to one point. The following estimate applies in both situations. We use the dyadic ranges $\pm[2^i,2^{i+1})$, $i\in\mathbb Z$, counting the two signs separately.

\begin{lemma}\label[lemma]{lem:sparse}
Let $n,N_1$ be positive integers. Suppose a finite set of points of total mass $W>0$ has separating lines $y=s_tx-a(s_t)$, $s_1<\dots<s_n$, with the same mass strictly below each and no point on a line. Suppose that one of the sequences
\[
 (s_t-s_0)_{t=1}^n \quad\text{for some }s_0\in\R,\qquad
 (a(s_t)-s_tx_0+y_0)_{t=1}^n \quad\text{for some }(x_0,y_0)\in\R^2
\]
has no zero term and at most $N_1$ terms in each dyadic range. Then for every $\xi>0$
\[
 \sum_{t<n}\mu(M(s_t)\setminus M(s_{t+1}))\le C_{\xi,N_1} n^\xi W .
\]
\end{lemma}

\begin{proof}
We normalize $W=1$ and couple the mass lost at each step to the mass gained, directing each edge $P\to Q$ from left to right by \eqref{eq:exchange}. A projective map turns the second sequence in the lemma into slopes. We first bound the transport in a few prescribed ranges at each endpoint. On the other edges we construct an increasing function by comparing the orders of the two coordinates at different scales.

We may use the second hypothesis throughout. For the first, taking $(x_0,y_0)=-2^e(1,s_0)$ gives
\[
 2^{-e}(a(s_t)-s_tx_0+y_0)=s_t-s_0+2^{-e}a(s_t).
\]
For a sufficiently large integer $e$ this changes dyadic indices by at most one after rescaling. A small perturbation puts $(x_0,y_0)$ off all lines through two points and all verticals through points, with $O(N_1)$ terms in each range.

With $M_t=M(s_t)$, the discrete Tchakaloff theorem~\cite[Theorem~1.1]{PSV17} applied to $1,\one_{M_t},\one_{M_t\setminus M_{t+1}}$ gives a probability measure $\mu'$ on the original points with
\begin{equation}\label{eq:compression}
 |\operatorname{supp}\mu'|\le 2n,\qquad
 \mu'(M_t)=\mu(M_t),\qquad
 \mu'(M_t\setminus M_{t+1})=\mu(M_t\setminus M_{t+1})
\end{equation}
for every applicable $t$. We use this measure for the coupling and again denote it by $\mu$.

Writing $(\bar x,\bar y)=(x-x_0,y-y_0)$, $\tilde a(s)=a(s)-sx_0+y_0$ and $v_P(s)=s\bar x_P-\bar y_P$, we have $P\in M(s)$ exactly when $v_P(s)>\tilde a(s)$. The projective map of~\cite[Remark~4.13]{OSW24}, up to a change of axes, gives
\begin{equation}\label{eq:projective}
 (\hat x,\hat y)=(-1/\bar x,\bar y/\bar x),\qquad
 v=\frac{\hat y_Q-\hat y_P}{\hat x_Q-\hat x_P}=v_P(s_{PQ})=v_Q(s_{PQ}),
\end{equation}
where $s_{PQ}$ is the original slope of $PQ$. On either side of $\bar x=0$, $\hat x$ increases with $x$. Edges crossing this vertical carry total mass at most one, the net increase of selected mass on the right~\cite[proof of Theorem~2.2]{ELSS73}.

For each $P$ let $\mathcal R_P$ be a union of at most $m_0$ dyadic ranges. With $\mu_{PQ}$ denoting the mass transported along an edge, we claim
\begin{equation}\label{eq:assigned}
 \sum_{P\to Q:\ v\in\mathcal R_P\cup\mathcal R_Q}\mu_{PQ}=O_{N_1}(m_0+1).
\end{equation}

For a range $\Gamma$ in $\mathcal R_P$, the slopes with $v_P(s)\in\Gamma$ form an interval. The samples there form a consecutive block. Since $s_{PQ}$ lies in the step of the edge, at most two steps meeting the interval can contribute without both samples in the block. Within it $O(N_1)$ steps have $\tilde a$ in $\Gamma$ at either end. For $P$ on the right, an entry at any remaining step requires $\tilde a$ to pass from above $\Gamma$ to below it. No point on the right can leave at this step, since $v_Q$ increases for every point $Q$ on the right. Hence such arrivals cross the vertical. On the left the same holds for departures by time reversal.

Entries and exits over the whole block differ in number by at most one. Thus the incident mass in the range is $O_{N_1}(\mu(P))$ plus at most twice the crossing mass at $P$ within the block. Distinct ranges give disjoint interior steps at $P$, so each crossing is charged at most once per endpoint. Summing over the points proves \eqref{eq:assigned}.

For a fixed $0<\psi<\xi/4$ we put $\tau=n^{-\psi}<1/2$ for large $n$. Edges incident to points of mass below $n^{-3}$ carry at most $2n(n-1)n^{-3}$ in total. If at most one point remains, every edge has already been counted. On each axis of the remaining $2\le N'\le2n$ points, we apply the tree construction of~\cite[proof of Lemma~3.6]{HM06} to the path of distinct coordinates with successive gaps as edge lengths. Each node splits at a largest gap $g$ until its coordinates agree. The scales $-\log g$ are nondecreasing down a path, and two coordinates at distance $D>0$ separate at a gap $D/(N'-1)\le g\le D$.

On each axis we retain the splits along the path to $P$ for which the child containing $P$ has relative mass at most $1-\tau$. When that mass is less than $\tau$, we also record a sign, $-1$ on the left and $+1$ on the right. The relative masses along the path have product at least $n^{-3}$, so we retain $O(\tau^{-1}\log n)$ splits and record at most $3/\psi$ signs.

For $i=\lfloor\log|v|\rfloor$ we merge the two lists of signs at $P$ in increasing order of scale, adding $i$ to the scales on the $\hat y$-axis and multiplying their signs by $\sgn(v)$. Ties preserve the order on each axis, with $\hat x$ first. For the resulting signs $\eta_k$ put
\[
 \Phi_P(v)=\sum_k\eta_k4^{-k},\qquad F_P(s)=\Phi_P(v_P(s)).
\]
At zero we take the right limit and at discarded points we use the zero function. For either sign of $v$ each pair in the two lists exchanges order at most once as $|v|$ increases. Thus $\|F_P\|_\infty\le1/3$ and its total variation is $O_\psi(1)$.

At $P$ the incident masses in slope order, positive for arrivals and negative for departures, have partial sums bounded in modulus by $\mu(P)$. At step endpoints they give the change of selected mass at $P$, and within a step they have one sign. Abel summation~\cite[(2.10.9)]{OW26} therefore bounds the signed sum weighted by $F_P$ by $\mu(P)(\|F_P\|_\infty+\operatorname{TV}(F_P))$. Summing over $P$ gives
\begin{equation}\label{eq:variation}
 \left|\sum_{P\to Q}\mu_{PQ}\bigl(F_Q(s_{PQ})-F_P(s_{PQ})\bigr)\right|\ll_\psi1 .
\end{equation}

For an edge between remaining points with separating scales $j,l$ on the two axes, \eqref{eq:projective} and the gap bounds imply $|j-(l+i)|\le1+\log N'$. At each point we assign both ranges of index $i$ whenever this inequality holds for two of its retained splits, one on each axis. Each pair gives $O(\log n)$ indices. By \eqref{eq:assigned} these ranges account for mass $O_{\psi,N_1}(1+n^{2\psi}\log^3 n)$.

Consider an uncounted edge $P\to Q$ on one side of the vertical. On each axis at least one endpoint retains the split separating $P$ from $Q$, since one child has relative mass at most $1/2$. Neither endpoint retains both splits, or the range of $v$ would have been assigned there. Thus $P$ retains one split and $Q$ the other. At either split the child at the endpoint that omitted it has relative mass greater than $1-\tau$. The other child has relative mass less than $\tau$ and contributes a sign.

The lists on each axis agree up to the split separating the endpoints. At an endpoint that records the sign of this split, no sign from the other axis can have shifted scale in the closed interval between $j$ and $l+i$, since that pair would assign the range of $v$. Thus in the two merged lists the common initial signs are followed at the same index $k$ by the signs from the two splits, also when $j=l+i$. Both $\hat x$ and $\sgn(v)\hat y$ increase along the edge. The signs are therefore $-1$ at $P$ and $+1$ at $Q$, so
\[
 F_Q(s_{PQ})-F_P(s_{PQ})\ge2\cdot4^{-k}-2\sum_{u>k}4^{-u}\ge4^{-6/\psi}.
\]
By \eqref{eq:variation} the total mass transported is $O_{\psi,N_1}(1+n^{2\psi}\log^3 n)=O_{\xi,N_1}(n^\xi)$.
\end{proof}

\section{The distribution of the slopes}\label{sec:directions}

Suppose henceforth that $d<1$, and put $p=1/d$, $\beta=1-d$ and $L=\log m$. We shall use $m$ intervals with nearly maximal lost mass to produce many pairs consisting of a point and a transposition at which it leaves $M$. The distribution of their slopes will determine where to subdivide the point set.

\subsection{Transpositions in a sweep}\label{sec:sampling}

We start with $m$ disjoint intervals of lost mass at least $\Psi(m)/2$ each. Applying \eqref{eq:compression} to their at most $2m$ distinct endpoints reduces the support to at most $4m$ points. Rounding the weights to multiples of $1/N$, $N=m^4$, with sum one and error at most $1/N$ per point, changes all these masses by $O(m/N)$. After replacement by $N$ generic points as in \Cref{sec:prelim}, we move the thresholds to the rank nearest $N$ times the original selected mass. This changes each endpoint set by mass $O(m/N)=o(\Psi(m))$. In the full sweep at this rank, truncation at the first attainment of a given loss~\cite[proof of Lemma~2.3]{OAI26} gives intervals $I_1,\ldots,I_m$ in slope order with
\begin{equation}\label{eq:windows}
 w(I_t)=w_0=\lfloor N\Psi(m)/4\rfloor/N=m^{-d+o(1)}.
\end{equation}

For each point $P$ lost on $I_t$ we fix one transposition in $I_t$ at which it leaves $M$. Its slope $S$ and limiting threshold satisfy
\begin{equation}\label{eq:threshold}
 a(S)=Sx_P-y_P .
\end{equation}
We give the $mw_0N$ pairs $f=(P,S)$ equal probabilities under $\Prob$. We write $P=(x(f),y(f))$. The slope determines the pair, and $(t,P)$ determines $S$. Each point has probability at most $1/(w_0N)$, since it occurs at most once per interval. With $H$ denoting entropy in bits~\cite[Chapter~2]{CT06},
\begin{equation}\label{eq:uncertainty}
 H(S\mid P)=H(t\mid P)=L+\log(w_0N)-H(P)\ge\beta L-o(L).
\end{equation}
A change of units, a shear and a translation put all abscissae and slopes in $(0,1)$.

For a law $(p_i)$ the information of outcome $i$ is $-\log p_i$. If $q_i\ge0$ and $\sum_i q_i\le1$, the log-sum inequality~\cite[Theorem~2.7.1]{CT06} and integration of the tail estimate in~\cite[(3.5), pp.~29--30]{Bar85} give, respectively,
\begin{equation}\label{eq:likelihood}
 \E\log(q_i/p_i)\le0,\qquad
 \E\bigl(\log(q_i/p_i)-t\bigr)_+\le 2^{-t}/\ln 2\quad(t\ge0).
\end{equation}
Products of such weights along paths in a finite tree have sum at most one over its leaves.

\subsection{Entropy at a split}

We use half-open dyadic cells. For samples in an interval $[x,x+\rho)$ the root is $[x-U,x-U+2\rho)$, with $U$ uniform on $[0,\rho)$, independently in each coordinate for rectangles. At every positive depth the shift is uniform modulo the cell width $h$. Thus for any fixed $z$ we have, as in~\cite[Section~5]{EMP23},
\begin{equation}\label{eq:shift}
 \Pr\{\operatorname{dist}(z,U+h\mathbb Z)\le u\}=\min(1,2u/h)\quad(u\ge0).
\end{equation}
For a finite law $\sigma$ independent of the shifts, write $Q_j$ for the cell of the sample at depth $j$ and $I_j^T=\min(T,-\log\sigma(Q_j))$. Only a small part of the information comes from splits near a midline.

\begin{lemma}\label[lemma]{lem:boundary}
For $T>0$ and $0<\kappa<1/2$, let $\partial$ consist of those depths $j$ where, in some coordinate, the distance to a child boundary is at most $\kappa$ times the corresponding side of $Q_j$. In one or two dimensions,
\begin{equation}\label{eq:grid}
 \E\sum_{j\in\partial}(I_{j+1}^T-I_j^T)\ll \kappa\log(2/\kappa)\,T .
\end{equation}
\end{lemma}

\begin{proof}
For a fixed sample in units of the root sides, let $m_j$ be the mass of its closed ball of radius $2^{-j}$ in the maximum norm, raised to $2^{-T}$ if smaller. The shift-independent increments $\delta_j=\log(m_j/m_{j+1})$ sum to at most $T$. If $l\ge1$ is least such that the ball of radius $2^{-j-l}$ lies inside the child, then $I_{j+1}^T-I_j^T\le\sum_{a<l}\delta_{j+a}$, with $a\ge0$, since the larger ball contains the parent. For $j\in\partial$ the term $\delta_{j+a}$ can occur only within $2^{-j}\min(\kappa,2^{-a})$ of a child boundary. By \eqref{eq:shift} its probability is $O(\min(\kappa,2^{-a}))$. Summation first in $j$ and then in $a$ gives \eqref{eq:grid}.
\end{proof}

We use the same notation for a cell and the event of belonging to it. In a shifted grid of slopes, $S_i$ is the cell of $S$ at depth $i$. We stop at the first cell $S_*$ with $\Prob(S_*)\le m^{-a_0}$, where $a_0=(1+d)/2$. Each slope has mass at most $1/m$. At a cell $V$ before stopping, denote the smaller conditional child probability by $\lambda(V)$ and binary entropy by $H_2$. A long succession of very unequal splits would put the smaller children in sparse directions.

\begin{lemma}\label[lemma]{lem:sparseforks}
Uniformly over shifts,
\begin{equation}\label{eq:small-branches}
 \lim_{\lambda_*\downarrow0}\limsup_{m\to\infty}
 \frac1L\sum_{\lambda(V)<\lambda_*}\Prob(V)H_2(\lambda(V))=0 ,
\end{equation}
where the sum is over cells before stopping. Consequently
\begin{equation}\label{eq:terminal}
 H(S_*)=a_0L+o(L),\qquad H(S_*\mid P)\ge(a_0-d)L-o(L).
\end{equation}
\end{lemma}

\begin{proof}
We first give mass $1/m$ to one of the sampled slopes in each $I_t$ and refine until each representative is alone. For a nonempty cell $V$, let $s(V)$ be the activity on the span of the intervals represented in $V$. Thus $2w_0\le s(V)\le1$. Disjoint descendants $W$ satisfy $\sum_W(s(W)/s(V))^q\le C_q$ for $q>p$ by \eqref{eq:powers}. For siblings along a single path from $V$, the same holds for every $q>1$.

Indeed, suppose $l$ siblings have activity at least $u s(V)$. Relative to a slope in the last cell of the path avoiding all endpoints, a sibling has length at least half its farthest distance. Each dyadic range therefore meets boundedly many siblings. Passing to the disjoint spans adds at most two spans meeting a range from outside. Restricting to the active points on the span of $V$ and applying~\cite[Lemma~2.2]{OAI26} as in \eqref{eq:ranks} gives a common rank at which at least $l/2$ spans lose mass at least $u s(V)/8$ each. Relative to the chosen slope, only $O(1)$ of their endpoints lie in each dyadic range. By \Cref{lem:sparse}, $lu\ll_\xi l^\xi$ for every $\xi>0$. Integration as in \eqref{eq:powers} proves the assertion.

Fix $1<q_1<p<q\le p+1$ and an integer $h>0$. Starting at $V$, we cut each path at the first descendant $W$ of conditional probability $\pi_W\le2^{-h}$ or at a leaf, then repeat from $W$. For the exits of one piece, writing $\rho_W=s(W)/s(V)$, we have
\[
 \sum_W\rho_W^q\le C_q,\qquad \sum_W\rho_W^{q_1}\le C_{q_1}2^h .
\]
In fact the nodes before exit are covered by at most $2^h$ paths to their maximal depths, since their terminal nodes are disjoint and have conditional mass greater than $2^{-h}$. The exits are siblings along these paths or children of their last nodes.

For $I_W=-\log\pi_W$ and $U_W=-\log\rho_W$, \eqref{eq:likelihood} applied to the two normalized bounds gives
\[
 \E\big[(I_W-qU_W)_++(I_W-q_1 U_W-h)_+\mid V\big]\ll_{q,q_1}1 .
\]
Choose $b>1$ and $\epsilon>0$ with $p(1-1/b)/q_1>1+\epsilon$. For $I_W>bh$ the second positive part, multiplied by $p/q_1$, dominates $(1+\epsilon)I_W-qU_W$. There are at most $1+L/h$ pieces. Along a path the $I_W$ sum to $L$ and the $U_W$ telescope to at most $dL+o(L)$ by \eqref{eq:windows}. Hence
\begin{equation}\label{eq:exits}
 L+\epsilon\,\E\sum_{I_W>bh} I_W\le q(dL+o(L))+O_{q,q_1}(1+L/h).
\end{equation}
Any child taken with conditional probability below $2^{-bh}$ ends a piece and contributes at most $I_W$ bits. Dividing \eqref{eq:exits} by $L$, letting $m$ and then $h$ tend to infinity, and finally taking $q\downarrow p$ proves that these choices contribute $o(L)$ in this iterated limit, uniformly over representatives.

To transfer the bound, in each $I_t$ we choose a pair $(P,S)$ maximizing the sum of $-\log\lambda(V)$ for smaller children taken before stopping with $\lambda(V)<\lambda_*$. The mean of this sum can only increase. The uniform law on the representatives differs from $\Prob$ on any cell by at most $2/m$, since only the two extreme strata can be split~\cite[p.~6 and (S.22)]{GCW19}. Thus on each chosen path the corresponding conditional child probability is at most
\[
 2\lambda(V)+4m^{a_0-1}\le\lambda(V)^{c_d}
\]
for small $\lambda_*$ and large $m$, uniformly in the shift. Indeed $\Prob(V)>m^{-a_0}$ and $\lambda(V)\ge1/(mN)=m^{-5}$, so we may take $c_d=(1-a_0)/10$. The chosen sum is therefore bounded by $1/c_d$ times the corresponding information on the representative path with cutoff $\lambda_*^{c_d}$. As $H_2(u)\le3u\log(1/u)$ for $0<u\le1/2$, this proves \eqref{eq:small-branches}.

The last split adds at most $\log(1/\lambda_*)$ bits unless counted in \eqref{eq:small-branches}. Thus the mean excess over $a_0L$ is $o(L)$. Each stopping cell contains slopes from at most $m^{1-a_0}+2$ intervals, since all but the extreme ones contribute their full mass. Consequently $H(t\mid S_*)\le(1-a_0)L+O(1)$, and \eqref{eq:uncertainty} gives \eqref{eq:terminal}.
\end{proof}

\subsection{Selection of slope intervals}\label{sec:segments}

We need two separated intervals of slopes even after the point $P$ is specified. A split of $V$ is \emph{balanced} if $\lambda(V)\ge\lambda_0$, where $0<\lambda_0<1/2$. For $0<\alpha,\gamma<1/2$ put
\[
 E_-=[0,1/2-\gamma),\qquad E_+=(1/2+\gamma,1).
\]
For $f=(P,S)$ let $\cG(f)$ consist of the balanced depths $i$ before stopping at which, given $P,S_i$, the slope rescaled from $S_i$ to $[0,1)$ has probability at least $\alpha$ in each of $E_-,E_+$. At such a depth the chosen half has conditional information at least $c_*=-\log(1-\alpha)$.

We can fix $\lambda_0,\alpha,\gamma>0$ so that for every large $m$ a shift satisfies
\begin{equation}\label{eq:good}
 \E|\cG(f)|\gg L .
\end{equation}
Indeed, by concavity the unbalanced splits contribute at most the sum in \eqref{eq:small-branches} to $H(S_*\mid P)$. By \eqref{eq:terminal} the balanced ones contribute $\gg L$ for small $\lambda_0$. Under the slope law each balanced split contributes at least $\ct=-\log(1-\lambda_0)$ bits, so every path has $O(L)$ such splits. Since $H_2(u)\to0$ as $u\downarrow0$, at $\gg L$ positions in expectation each half has conditional mass at least $2\alpha$ for some $\alpha>0$. There the conditional information of either half is bounded below. Applied given $P$, with $T=\log(mN)$, \eqref{eq:grid} bounds the expected number of these positions within $\gamma |S_i|$ of the midpoint by $O_\alpha(\gamma\log(2/\gamma)L)$. Thus the expected number for which this neighbourhood has conditional mass at least $\alpha$ is at most $1/\alpha$ times that bound. Some shift therefore gives \eqref{eq:good} for small $\gamma$.

For this shift we number the balanced splits along each path. We cut immediately before splits whose numbers lie in one fixed residue class modulo $K$, beginning at the root and ending at $S_*$. These cuts depend only on the slope cells seen so far. A \emph{segment} runs from one cut up to the next, excluding the split at its end. There are $O(\cN)$ segments for $m$ large compared with $K$, where $\cN=L/K$. A segment between successive cuts at balanced splits is \emph{complete}. For segment $l=1,2,\ldots$ with initial and final cells $I,J$, put
\begin{equation}\label{eq:segment}
 a_l=-\log\Prob(J\mid I),\qquad
 \sum_l a_l=-\log\Prob(S_*),\qquad a_l\ge \ct K\ \text{on complete segments}.
\end{equation}

In \Cref{sec:upper} we estimate the information from blocks of $B$ consecutive depths. The blocks will depend on a horizontal interval chosen later, so the next estimate holds for all disjoint blocks in the segment.

\begin{proposition}\label[proposition]{prop:segments}
There are $g_0,g>0$, $\Lambda\ge1$ and a sequence $m\to\infty$ with the following property. Put $\nu=c_*g/8$. For sufficiently large integers $B$, then $K$, then $m$ in the sequence, one can choose the residue class and select complete segments, at least $g_0\cN$ in expectation, using only $P$ and the final cell $J$ for each selection. Each selected segment contains at least $gK$ depths in $\cG(f)$, and the depth of $J$ also belongs to $\cG(f)$. For any $n_B$ disjoint blocks of $B$ consecutive depths in the segment leaving $n_u$ of its depths in $\cG(f)$ uncovered,
\begin{equation}\label{eq:cover}
 a_l\le\Lambda K,\qquad a_l\le n_B(B+4\log B)+\nu K+\Lambda n_u .
\end{equation}
\end{proposition}

\begin{proof}
We group the balanced splits in order, $K$ at a time. Within each group, every depth in $\cG(f)$ after the first $\lceil gK\rceil$ such depths has $gK$ or more predecessors in $\cG(f)$ among the last $K$ balanced splits. Omitting the first group leaves $\gg L$ such endpoints in expectation by \eqref{eq:good} for small $g$. Averaging over residue classes gives $\gg\cN$ complete segments ending there in expectation. By \eqref{eq:segment} and \eqref{eq:terminal} this remains true if we require $a_l\le\Lambda_1K$ for a large constant $\Lambda_1$.

We bound the information between successive depths in $\cG(f)$. For each depth before stopping let $\iota_i=-\log\Prob(S_{i+1}\mid S_i)$ and let $T_i$ be the sum of the $\iota_j$ from $i$ up to but excluding the next depth in $\cG(f)$ strictly after $i$, or infinity if none exists. The functions
\[
 F_m(t)=L^{-1}\E\sum_{i:T_i\le t}\iota_i
\]
are nondecreasing and uniformly bounded. Passing to a subsequence, they converge at every positive integer to $F(t)$. For any $\epsilon>0$ we fix an integer $t_0$ with $\sup_{t\ge1,\ t\in\mathbb N}F(t)-F(t_0)<\epsilon$. On the segments retained above $T_i\le\Lambda_1 K$, since the depth of $J$ lies in $\cG(f)$. The expected sum of $\iota_i$ with $T_i>t_0$ over these segments is therefore bounded by $L(F_m(\lceil\Lambda_1 K\rceil)-F_m(t_0))\le2\epsilon L$ for fixed large $K$ and all sufficiently large $m$.

For a balanced $i$ put $\Delta_i=(-\log\Prob(S_{i+B}\mid S_i)-B-2\log B)_+$ in the full tree. Uniform weights on $2^B$ cells in \eqref{eq:likelihood} give $\E\sum_{i\ {\rm balanced}}\Delta_i\ll L/B^2$. By Markov's inequality, all but $O((\epsilon+B^{-2})\cN/\nu)$ of the retained segments in expectation satisfy
\[
 \sum_{i:T_i>t_0}\iota_i+\sum_{i:\,S_i\text{ balanced}}\Delta_i\le\nu K/2,
\]
with both sums restricted to the segment.

Cutting such a segment at its depths in $\cG(f)$ gives gaps in each of which the terms $\iota_i$ with $T_i\le t_0$ sum to at most $t_0$, starting at the first such term. Within a block meeting $\cG(f)$, the gaps between its first and last depths in $\cG(f)$ contribute at most $B+2\log B+\Delta_i$, where $i$ is the first of these depths. Every remaining gap ends at an uncovered depth in $\cG(f)$, the first such depth of a block or the segment end. Hence
\[
 a_l\le n_B(B+2\log B)+t_0(n_u+n_B+1)+\nu K/2 .
\]
This gives \eqref{eq:cover} for $\Lambda=\max(\Lambda_1,t_0)$ and large $B,K$. Of the retained segments we select all satisfying \eqref{eq:cover} for every choice of blocks. Indeed, $J$ determines its ancestors and the cuts, and $P$ then determines membership in $\cG(f)$ through $J$. The expectation follows for small $\epsilon$ and large $B$.
\end{proof}

\section{Activity on subsets and subdivision into rectangles}\label{sec:mass}

Within each segment we refine the slope, locate $P$ in a strip and, on selected segments, subdivide the strip into rectangles. Restricting to a set $U$ of points changes the rank whenever a transposition crosses its boundary. To retain \eqref{eq:powers} we count the mass crossing that boundary.

\subsection{Restriction to a set of points}

Each transposition transports mass $1/N$ from the departing to the entering point. To estimate the probability of sampling a lost point in $U$, we also sample the sweep at the successive endpoints of the $I_t$. On each step of positive loss $w$ in this sweep, each lost $P$ sends mass $\mu(P)\mu(Q)/w$ to each gained $Q$.

For a slope interval $I$, write $\Phi(I,U),\Phi'(I,U)$ for the masses transported with exactly one endpoint in $U$ in the two cases, counting only steps contained in $I$. With $A_I$ the set of points active in the full sweep on $I$, we put
\begin{equation}\label{eq:local}
 r(I,U)=\mu(A_I\cap U)+\Phi(I,U)+\Phi'(I,U).
\end{equation}

\begin{lemma}\label[lemma]{lem:local}
For $q>p$ and disjoint slope cells $J\subset I$,
\begin{equation}\label{eq:local-packing}
 \sum_J r(J,U)^q\le C_q r(I,U)^q .
\end{equation}
If an event of probability $2^{-\ell}>0$ under $\Prob$ implies $S\in I$ and $P\in U$, then uniformly
\begin{equation}\label{eq:local-probability}
 -\log r(I,U)\le\ell-\beta\min(\ell,L)+o(L).
\end{equation}
\end{lemma}

\begin{proof}
We keep $A_I\cap U$ and replace the outside endpoint of each crossing by a separate point of mass $1/N$. Within $I$ we sample on both sides of every transposition, at cell boundaries and at the endpoints of the $I_t$, moving any cut at a tie just to its left. Any finite set of further slopes without ties may be included. At a crossing of slope $s$ write $a(s)$ for the common value of $sx-y$ at the endpoints. With $\varsigma=1$ for an entering outside point and $\varsigma=-1$ for a departing one, its replacement is
\begin{equation}\label{eq:replacement}
 (x,y)=(\varsigma x_*,s\varsigma x_*-a(s)),\qquad
 x_*>\max_{s,t}\frac{|a(t)-a(s)|}{|t-s|},
\end{equation}
where $s$ ranges over crossings in $I$ and $t$ over sampled slopes. Since $tx-y-a(t)$ has the sign of $\varsigma(t-s)$, the replacement changes sides only at $s$, preserving the rank. The activity on each $J$, including $I$ itself, is $\mu(A_J\cap U)+\Phi(J,U)$. Thus \eqref{eq:powers} and $\sum_J\Phi'(J,U)\le\Phi'(I,U)$ give \eqref{eq:local-packing}.

Write $r=r(I,U)$. At most two intervals $I_t$ intersect $I$ without lying in it. In each, the pairs in the event have distinct points of $A_I\cap U$, so these intervals contribute at most $2r/(mw_0)$ to its probability. On each $I_t\subset I$, let $u,v$ be the fractions of lost and gained mass in $U$. For $u\le1/2$ this interval contributes $w_0(u+v-2uv)\ge w_0u$ to $\Phi'(I,U)$ and at most $u/m$ to the probability. For $u>1/2$ the lost points in $U$ alone give activity at least $w_0/2$. Hence by \eqref{eq:powers}
\[
 2^{-\ell}\le\frac{3r}{mw_0}+\frac{C_q}{m}(2r/w_0)^q,\qquad
 r\gg_q w_0\min\{2^{L-\ell},2^{(L-\ell)/q}\}.
\]
Taking logarithms and using \eqref{eq:windows} gives \eqref{eq:local-probability} as $q\downarrow p$, uniformly since $(L-\ell)_+\le L$.
\end{proof}

\begin{lemma}\label[lemma]{lem:chains}
Suppose $I$ has left endpoint $s_I$ and $U$ has horizontal extent at most $\rho$. In coordinates $(x,y-s_Ix)$ there is a family of weighted rightward polygonal paths, allowing singletons, of slopes in $[0,|I|]$ and total mass $O(r(I,U))$ such that for every axis-parallel rectangle $Q$,
\begin{equation}\label{eq:paths}
 r(I,U\cap Q)\ll\text{mass of paths meeting }Q .
\end{equation}
In particular for a partition into horizontal strips $T$ of height $A|I|\rho$, $A\ge1$,
\begin{equation}\label{eq:strips}
 \sum_T r(I,U\cap T)\ll r(I,U).
\end{equation}
\end{lemma}

\begin{proof}
We use the chains of~\cite[proof of Lemma~2.4]{OAI26} for both transports, clearing denominators to match equal units at each step. By \eqref{eq:exchange} the shear gives the asserted slopes. A maximal portion with both endpoints of each edge in $U$ starts either in $A_I\cap U$ initially selected or just after an entry into $U$. These portions therefore have total mass at most $2\mu(A_I\cap U)+\Phi+\Phi'$. We add as singletons the active points in $U$ and the inside endpoints of crossing edges with their respective masses, a further $r(I,U)$. Those in $Q$ account for the active points and previously cut edges there. A path is nondecreasing in both coordinates, so it enters $Q$ at most once and leaves at most once~\cite[p.~25]{OAI26}. This accounts for the remaining boundary crossings in \eqref{eq:paths}. Each path rises by at most $|I|\rho$ and meets at most two strips.
\end{proof}

\subsection{The horizontal and vertical choices}\label{sec:rules}

For fixed auxiliary choices the preceding outcomes determine a set $U\ni P$ and an interval $Y$ of width $\rho$ containing the abscissae in $U$. Initially $U$ is the whole set and $Y=[0,1)$. Let $\sigma$ be the law of $(P,S)$ given these outcomes. In a segment from $I$ to $J$ we record
\[
 e=(J,T,\eta),
\]
where $T$ is the strip of height $A|J|\rho$ containing $P$ in \eqref{eq:strips}, using $J$ in place of $I$, and $\eta$ indicates selection in \Cref{prop:segments}. We replace $U$ by $U\cap T$. If $\eta=0$ we keep $Y$ and stop the segment.

For $\eta=1$ we bisect a randomly shifted root of twice the dimensions of $Y\times T$ in both coordinates $(x,y-s_Jx)$ at each depth (\Cref{fig:subdivision}). All pairs with the same preceding outcomes use the same horizontal grid, chosen before conditioning on $e$. The shifts are independent of $(P,S)$ and of one another, with separate vertical shifts for different $e$. Under $\sigma_e=\sigma(\cdot\mid e)$ the sample lies in a rectangle $Q_j$ with horizontal projection $X_j$ at depth $j$. Its left--right choice has information
\begin{equation}\label{eq:horizontal}
 u_j=-\log\sigma_e(X_{j+1}\mid Q_j).
\end{equation}
We stop at the first rectangle $Q$ of $\sigma_e$-mass at most $2^{-D}$ or containing a single point, and put $\mathscr I=-\log\sigma_e(Q)$.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{fig_subdivision.pdf}
\caption{The subdivision of $Q_j$ before and after the shear in \Cref{lem:chains}, with $s_I=1/4$, $|X_j|=168$, $\theta=|I|=1/7$ and $A=4$. In the sheared rectangle, a path $\mathcal P$ meets only the lower child in the left half and crosses the midline in the right half. Its slopes lie in $[0,\theta]$, so throughout the right half it stays in the shaded band of half-width $\theta|X_j|/2$.}
\label{fig:subdivision}
\end{figure}

For $D\ge1$, $C>4$ and $0<\kappa<1/2$ the following choices complete the outcome.

\begin{itemize}
\item If $D\le\mathscr I\le CD$, we record $Q$ and the rectangle $V$ reached after $j_A=\lceil\log A\rceil+2$ further subdivisions. We restrict $U$ further to $U\cap V$ and replace $Y$ by the horizontal projection of $V$. The extra depth locates the sample to within a fraction $1/A$ of the leaf height.
\item All singletons of mass greater than $2^{-D}$ receive one common symbol.
\item If $\mathscr I>CD$, we record a point $P_0$ in a different child of the parent of $Q$, and whether the sample is within $\kappa$ times the corresponding side of either midline of this parent.
\end{itemize}

In the last two cases $Y$ is unchanged and we make no further restriction on $U$. For the choice of $P_0$, we mark one point in a heaviest child of each minimal rectangle of mass greater than $2^{-D}$, treating a singleton as indivisible. These minimal rectangles are disjoint, so at most $2^D$ points are marked. If $\mathscr I>CD$, the child $Q$ has less than a quarter of its parent's mass. It therefore contains no mark, while its parent contains at least one. We take the first such mark in a fixed order. The label has conditional entropy at most $D+1$ bits. In \Cref{sec:lower} the distance to $P_0$ will detect the depth of the split.

By \Cref{prop:segments} and induction, $(P,J)$ determines all outcomes through this segment. Thus for $S_i=J$ and its descendants,
\begin{equation}\label{eq:history}
 \cL(S\mid P,S_i,\text{outcomes through }J)=\cL(S\mid P,S_i),
\end{equation}
where $\cL$ denotes distribution. This preserves the probabilities defining $\cG(f)$.

To bound the contribution of an individual horizontal split, we average over $R$ thresholds on the same grid. For $\delta>0$ and an integer $R\ge1$ the law of $D$, independent of $(P,S)$ and the shifts, is
\begin{equation}\label{eq:thresholds}
 D_h=\delta K2^{-h}\ (0\le h<R),\quad
 \Pr(D=D_h)=\frac1{ZD_h},\quad Z=\frac{2^R-1}{\delta K},\quad
 \bar D=\E D=R/Z .
\end{equation}
Each scale contributes equally to $\bar D$. The shifts and threshold are drawn independently for each segment. For the event $G=\{D\le\mathscr I\le CD\}$ we put
\begin{equation}\label{eq:total}
 W_*=\bar D\cN,\qquad
 \cH=\E\sum_G\sum_{j} u_j,\qquad
 \cM=\E\sum_G\mathscr I,\qquad
 \cD=\E\sum_{\mathscr I>CD}D .
\end{equation}
The sums run over selected segments, and $j$ over proper ancestors of the leaf. We compute information for fixed auxiliary choices and average over them.

We keep $C$ sufficiently large and use the order
\begin{equation}\label{eq:hierarchy}
 1/m\ll1/K\ll q-p\ll1/R\ll\delta\ll1/B\ll\kappa\ll1/A\ll1/C .
\end{equation}
Thus $p<q\le p+1$, the smallest $D_h$ is at least one, and $m$ runs through the sequence of \Cref{prop:segments}. An error $o(W_*)$ divided by $W_*$ tends to zero in successive upper limits, first $m\to\infty$, then $K\to\infty$, $q\downarrow p$, and so on to $A\to\infty$. In particular
\begin{equation}\label{eq:scales}
 W_*/L=R\delta/(2^R-1),\qquad \cN/W_*=1/\bar D .
\end{equation}
We will prove $\cH\ge\beta g_0 W_*-o(W_*)$ in \Cref{sec:lower} and $\cH=o(W_*)$ in \Cref{sec:upper}.

\subsection{Information in successive segments}

In segment $l$ write $\tilde a_l,v_l,z_l$ for the successive information in $J$, in $T$ and in the remaining outcome including $\eta$, each given all preceding choices. By comparison, $a_l$ in \eqref{eq:segment} conditions only on $I$. Their totals $\tilde a,v,z$ sum to the full information $\ell=\tilde a+v+z$. Let $r_f$ be the final value of \eqref{eq:local}. At each refinement from $I$ to $J$ we have
\begin{equation}\label{eq:base}
 \E_\sigma\log\frac{r(I,U)}{r(J,U)}
 \ge d_q H_\sigma(J)-O_q(1),\qquad d_q=1/q ,
\end{equation}
by \eqref{eq:local-packing} and \eqref{eq:likelihood}. Here $U$ denotes the point set at the start of the segment.

\begin{lemma}\label[lemma]{lem:history}
In the order \eqref{eq:hierarchy},
\begin{align}
 \E[-\log r_f]&\le d\,\E\ell+o(W_*),&
 \cM+\cD&\ge g_0 W_*-o(W_*),\label{eq:terminal-mass}\\
 \E z&\le\cM+\cD+O_A(\cN),&
 \E\Big[v+z+\sum_l|\tilde a_l-a_l|\Big]&=O_C(W_*).\label{eq:parameters}
\end{align}
\end{lemma}

\begin{proof}
The indicator $\eta$ and the distinction between the three cases have bounded entropy. On $G$ the information of $Q$ given this case is at most $\mathscr I$, and the next $j_A$ subdivisions have conditional entropy at most $2j_A$. For $\mathscr I>CD$ the label has entropy at most $D+1$. Summing over the $O(\cN)$ segments gives the bound for $\E z$ in \eqref{eq:parameters}, hence $\E z=O_C(W_*)$ by \eqref{eq:total}.

To estimate the contribution from $\ell\ge L$ in \eqref{eq:local-probability}, we use a nonnegative random variable $E$ of mean $O_{q,A}(\cN)$ such that
\begin{equation}\label{eq:mass-tail}
 d_q\tilde a+v\le-\log r_f+E,\qquad
 \sum_l(\tilde a_l-a_l)_+\le E,\qquad z\le C\sum_l D_l+E ,
\end{equation}
where $D_l$ denotes the threshold in segment $l$. Indeed, at each slope and strip choice we use \eqref{eq:likelihood} with weights given by the summands of \eqref{eq:local-packing} and \eqref{eq:strips} divided by their respective upper bounds. The positive parts of the resulting errors have expectation $O_q(1)$ per segment. Restricting further to $V$ increases activity by at most a constant factor by \eqref{eq:paths}. The logarithmic ratios telescope from initial activity at most one. The other two bounds follow in the same way with weights $2^{-a_l}$ and uniform weights on the $O_A(2^{CD_l})$ possible remaining outcomes.

By \eqref{eq:segment} and \eqref{eq:mass-tail}, $\tilde a-\sum_l a_l\le\sum_l(\tilde a_l-a_l)_+\le E$, so $\tilde a\le-\log\Prob(S_*)+E$. Since $\sum_l D_l=O(\delta L)$, \eqref{eq:local-probability} and \eqref{eq:mass-tail} give
\[
 \beta\min(\ell,L)\le(1-d_q)\tilde a+z+E+o(L)
 \le (1-d_q)(-\log\Prob(S_*))+O(C\delta L)+3E+o(L).
\]
Write $E_*=-\log\Prob(S_*)-a_0L\ge0$. On $\ell\ge L$, for small $\delta,q-p$ and large $m$, the last display gives $\beta(1-a_0)L/2\le E_*+3E$. Since $\E E_*=o(L)$ by \eqref{eq:terminal}, we obtain
\[
 L\Pr(\ell\ge L)=O_{q,A}(\cN)+o(L)=o(W_*)
\]
by \eqref{eq:scales}. Since $\ell\le\log(mN)=5L$, we have $\E(\ell-L)_+=o(W_*)$. Writing $\ell-\beta\min(\ell,L)=d\ell+\beta(\ell-L)_+$ in \eqref{eq:local-probability} gives the first inequality in \eqref{eq:terminal-mass}.

On $\ell<L$ each initial sequence of outcomes ending with $e$ has probability greater than $1/m$. Since $\Prob(P)\le 1/(Nw_0)$, we have $\sigma_e(P)\le m/(Nw_0)=m^{d-3+o(1)}<2^{-D_l}$ for fixed $K$ and large $m$. Thus in each selected segment $\mathscr I\ge D_l$ even if the subdivision reaches a singleton, and \eqref{eq:total} counts either $\mathscr I$ or $D_l$ towards $\cM+\cD$. Selection precedes the independent draw of $D_l$, so by \Cref{prop:segments}
\[
 \cM+\cD\ge \E\sum_{l\ \mathrm{selected}}D_l-O(\delta L)\Pr(\ell\ge L)
 \ge \bar D\,g_0\cN-o(W_*) .
\]

Finally \eqref{eq:mass-tail} and \eqref{eq:terminal-mass} imply
\[
 \beta\E v\le(d-d_q)\E\tilde a+d\E z+o(W_*)=O_C(W_*),
\]
since $(d-d_q)L=o(W_*)$. The full sequence of outcomes determines $S_*$, so $\sum_l a_l\le\ell$ pointwise. By $|x|=2x_+-x$ and \eqref{eq:mass-tail}, the remaining bound in \eqref{eq:parameters} follows on taking expectations in
\[
 \sum_l|\tilde a_l-a_l|=2\sum_l(\tilde a_l-a_l)_++\sum_l a_l-\tilde a\le 2E+v+z .\qedhere
\]
\end{proof}

\Needspace{10\baselineskip}
\section{The lower bound for horizontal information}\label{sec:lower}

On $G$ the path to $Q$ records both a horizontal and a vertical choice at each split. The paths of \Cref{lem:chains} account for nearly all the vertical information. When $\mathscr I>CD$, many different leaves can have the same label. The lines through their points pass the marked point at different heights, and \Cref{lem:sparse} then improves \eqref{eq:base} at the next slope refinement.

\subsection{Vertical choices}

For fixed $e=(J,T,1)$ let $U$ now denote the point set after restriction to $T$. We claim that, averaging over $\sigma_e$ and the shifts at fixed $D$,
\begin{equation}\label{eq:vertical}
 \E\left[\one_G\log\frac{r(J,U)}{r(J,U\cap V)}\right]
 \ge \E\left[\one_G\Big(\mathscr I-\sum_j u_j\Big)\right]
       -O\left(1+CD\,\frac{\log A}A\right).
\end{equation}

For a fixed grid and a path $\mathcal P$ of \Cref{lem:chains}, we assign weights to the children of each rectangle. Horizontal choices have the probabilities in \eqref{eq:horizontal}. Within a horizontal half we give weight zero to vertical choices missing $\mathcal P$, weight one to a unique choice meeting it, and the conditional $\sigma_e$-probabilities if both meet it. The resulting products over leaves sum to at most one.

Suppose $\mathcal P$ meets $V$. At a split where both vertical choices in the chosen half meet $\mathcal P$, the path crosses the midline there (\Cref{fig:subdivision}). Its rise across that half is at most $|J|\,|X_j|/2$. Since $V$ has height at most $2^{-j_A}$ times that of the leaf, the sample is within $2/A$ of the midline in units of the parent height. Let $E_\partial$ be the sum of $-\log\sigma_e(Q_{j+1}\mid Q_j)$ over all splits above $Q$ this close to a midline. The weight of $Q$ for this path is at least $2^{-\sum_j u_j-E_\partial}$.

Averaging the weights with respect to normalized path masses gives weights $\omega_Q$. By \eqref{eq:paths} the fraction of paths meeting $V$ is $\gg r(J,U\cap V)/r(J,U)$. Thus on $G$
\[
 \log\frac{r(J,U)}{r(J,U\cap V)}
 \ge\mathscr I-\sum_j u_j-E_\partial+\log\frac{\sigma_e(Q)}{\omega_Q}-O(1).
\]
The negative part of the last logarithm has bounded expectation by \eqref{eq:likelihood}. On $G$ the cumulative information through the leaf never exceeds $CD$, so \eqref{eq:grid} with cap $CD$ proves \eqref{eq:vertical}.

\subsection{Separating lines at different heights}

For the next estimate $\pi$ is any law of $(P,S)$ supported on $S\in I$, $P\in U$. The slope cells $J$ partition $I$, and $\pi_J=\pi(S\in J)$. Fix a point $(x_0,y_0)$ and write $\Upsilon=a(S)-Sx_0+y_0$.

\begin{lemma}\label[lemma]{lem:dispersed}
There are constants $c_1,c_2>0$ depending only on $d$ such that for $p<q\le p+1$ the following holds. If $u\ge1$ and $F\subset\{\Upsilon\ne0\}$ satisfies $\pi(F\cap\{\Upsilon\in\Gamma\})\le2^{-u}$ for every dyadic range $\Gamma$, then
\begin{equation}\label{eq:gain}
 \E_\pi\log\frac{r(I,U)}{r(J,U)}
 \ge d_q H_\pi(J)+c_1u\left(\pi(F)-\sum_{\pi_J>2^{-c_2u}}\pi_J\right)-O_q(1).
\end{equation}
\end{lemma}

\begin{proof}
We normalize $r(I,U)=1$ and take $c_2=2(p+1)+1$. We first remove from $F$ the cells with $\pi_J>2^{-c_2u}$. Among the remaining cells, at most $C_q2^{2qu}$ have $r(J,U)>2^{-2u}$ by \eqref{eq:local-packing}. Removing these decreases the mass by at most $C_q2^{2qu-c_2u}\le C_q2^{-u}$. We group the remaining cells in slope order, ending each group as soon as the retained mass reaches $2^{-u}$ and omitting the last incomplete group. Each group has retained mass between $2^{-u}$ and $2^{1-u}$. Since each range has mass at most $2^{-u}$ on $F$, its conditional probabilities in these groups sum to at most one.

These probabilities form a fractional matching saturating the groups. By integrality of the bipartite matching polytope~\cite[Theorem~1]{Vem03}, each group has a representative $(P,S)$ in $F$ with the representatives in distinct dyadic ranges of $\Upsilon$. For each representative we take a slope $t$ just to the right of $S$ in the same cell, before the next transposition. With $a(t)$ midway between the two ranks, \eqref{eq:threshold} gives $a(t)\to a(S)$ as $t\downarrow S$. We can therefore arrange that
\[
 |a(t)-tx_0+y_0-\Upsilon|<|\Upsilon|/2 .
\]
The sign is unchanged and the dyadic index changes by at most one. Each signed range thus contains at most three of the new values. We include all these slopes among the samples before choosing $x_*$ in \eqref{eq:replacement}.

For each interior group $g$, the samples for its two neighbours delimit an interval containing all its cells. Write $s_g,w_g$ for the activity and lost mass there in the sweep constructed in \Cref{lem:local}. For groups of one parity the intervals are disjoint in steps. Applying \eqref{eq:powers} and \Cref{lem:sparse} to each parity gives
\[
 \sum_g s_g^q\ll_q1,\qquad
 \sum_g w_g\ll_\xi 2^{\xi u},\qquad
 \sum_g s_g\ll_q 2^{(1-1/q)u},
\]
the last by H\"older's inequality. With $\xi=(1-a_0)/2$, the groups at the ends and those with $w_g>2^{-a_0u}$ have total retained mass $O(2^{-(1-a_0)u/2})$. We omit them.

For the remaining cells $\cJ$ the activity in the sweep of \Cref{lem:local} is at most $2^{-2u}$. By \eqref{eq:shallow} within each group and $\sum_J\Phi'(J,U)\le1$,
\[
 \sum_{J\in\cJ}r(J,U)^q
 \ll_q 2^{-a_0(q-1)u}\sum_g s_g+2^{-2(q-1)u}
 \ll_q 2^{-c_4u},\qquad c_4=(p-1)(a_0-d)>0 .
\]
Thus multiplying $r(J,U)^q$ by $2^{c_4u}$ on $\cJ$ still gives a bounded sum over all cells. Using these normalized weights in \eqref{eq:likelihood} improves \eqref{eq:base} by $c_4u\,\pi(\bigcup\cJ)/q$ up to $O_q(1)$. The exponentially small discarded masses contribute bounded errors, proving \eqref{eq:gain} with $c_1=c_4/(p+1)$.
\end{proof}

\begin{proposition}\label[proposition]{prop:lower}
We have $\cH\ge\beta g_0W_*-o(W_*)$.
\end{proposition}

\begin{proof}
We apply \eqref{eq:gain} in the segment following a leaf with $\mathscr I>CD$. It suffices to consider labels of $\sigma_e$-probability at least $2^{-2D}$ indicating distance greater than $\kappa$ times the corresponding side from both midlines. Indeed, the other labels have total probability $O(2^{-D}+\kappa\log(2/\kappa))$ on average over the shifts. There are at most $2^{D+1}$ labels, and the last split leading to such a leaf contributes at least $(C-1)D$ in \eqref{eq:grid} with cap $CD$. After weighting by $CD$ and summing over the segments, the excluded labels contribute $o(W_*)$.

Let $\pi$ be the conditional law for a remaining label with marked point $P_0=(x_0,y_0)$. At the depth $j$ of the parent of $Q$, the points $P$ and $P_0$ lie in different children. In the sheared coordinates their maximum distance in units of the parent sides lies between $\kappa$ and one. By \eqref{eq:threshold}
\begin{equation}\label{eq:projection}
 \Upsilon=(S-s_J)(x_P-x_0)-\big[(y_P-s_Jx_P)-(y_0-s_Jx_0)\big].
\end{equation}
In units of $|J|\,|X_j|$ the right side is $tb_x-b_y$, where $t=(S-s_J)/|J|$, $b_x=(x_P-x_0)/|X_j|$ and $b_y$ is the sheared vertical difference divided by $|J|\,|X_j|$. Hence $\kappa\le\max(|b_x|,|b_y|)\le A$. Given $P$, the law of $t$ assigns mass at least $\alpha$ to each of $E_-,E_+$ by selection and \eqref{eq:history}. If both intervals contained a $t$ with $|tb_x-b_y|<\epsilon$, their separation by $2\gamma$ would give $|b_x|\le\epsilon/\gamma$ and $|b_y|\le\epsilon+\epsilon/\gamma$. For small $\epsilon=\epsilon(\kappa,\gamma)>0$ the event
\[
 F=\{\epsilon\le|\Upsilon|/(|J|\,|X_j|)\le 2A\}
\]
therefore has $\pi$-mass at least $\alpha$.

For fixed $P_0$ each dyadic range on $F$ allows only $O_{A,\kappa,\gamma}(1)$ depths $j$, and for each $j$ the parent contains $P_0$ and has at most four children. Each possible $Q$ has mass less than $2^{-CD}$ before conditioning on the label. Thus the mass in any range on $F$ is $O_{A,\kappa,\gamma}(2^{-(C-2)D})\le 2^{-CD/2}$ for large $K$. The depth of $J$ belongs to $\cG(f)$ and thus precedes stopping. The next segment starts at $J$, so \eqref{eq:gain} applies to its slope choice with $u=CD/2$.

The subtracted mass in \eqref{eq:gain} is the conditional probability that $\tilde a_{l+1}<c_2 CD_l/2$. Since $c_2 C\delta<\ct$, on a complete next segment this requires $a_{l+1}-\tilde a_{l+1}\ge\ct K/2$. Only the last segment can be incomplete after a selected one. Summing the penalties by conditional expectation and using \eqref{eq:parameters} gives a bound
\[
 O\left(C\delta K+C\delta\,\E\sum_l|\tilde a_l-a_l|\right)=o(W_*).
\]
Together with \eqref{eq:base} elsewhere, the slope steps thus contribute at least $d_q\E\tilde a+c_1\alpha C\cD/2-o(W_*)$ to the expected logarithmic decrease of activity.

The strip choices contribute at least $\E v-O(\cN)$ by \eqref{eq:strips} and \eqref{eq:likelihood}. The subdivisions on $G$ contribute at least $\cM-\cH-o(W_*)$ by \eqref{eq:vertical}, since $\E\sum_l D_l=O(W_*)$. Telescoping and using \Cref{lem:history} gives
\begin{align*}
 d_q\E\tilde a+\E v+\cM-\cH+c_1\alpha C\cD/2
 &\le \E[-\log r_f]+o(W_*)\\
 &\le d(\E\tilde a+\E v+\cM+\cD)+o(W_*).
\end{align*}
Since $(d-d_q)\E\tilde a=o(W_*)$, choosing $C$ with $c_1\alpha C/2\ge1$ gives $\cH\ge\beta(\cM+\cD)-o(W_*)$. Now \eqref{eq:terminal-mass} proves the result.
\end{proof}

\section{The upper bound and the proof of the packing theorem}\label{sec:upper}

We fix the preceding outcomes and the spatial grids of one segment. Under the conditional law $\sigma$ we number slope depths from zero at the initial cell and write $J=S_{\bar n}$ for the final cell. The terminal depth $\bar n$ depends only on the slope. Every path has at most $K$ balanced splits. We use the same numbering for $\cG(f)$, whose defining probabilities are preserved by \eqref{eq:history}. Here $Q_j$ and $X_j$ refer to the full spatial grid before stopping, and $\sigma(e,Q_j)$ is the mass of all pairs with outcome $e$ in rectangle $Q_j$.

\begin{proposition}\label[proposition]{prop:incidence}
For every $\epsilon>0$, for $B$ sufficiently large in terms of $A,\kappa,\epsilon$ and then $K$ sufficiently large, there are a set $\cE$ of pairs and sets $\cX(f)$ of horizontal depths, independent of $D$, with
\begin{equation}\label{eq:exception}
 \sigma(\cE)\le\epsilon,\qquad \E_\sigma|\cX(f)|\le C_B .
\end{equation}
Here $C_B$ is uniform in the preceding outcomes, the grids and $K$. Suppose two pairs $f,f'$ with $f\notin\cE$ have the same $e=(J,T,1)$ and $Q_j$, with $|x(f)-x(f')|\ge\kappa|X_j|$. If $j\notin\cX(f)\cup\cX(f')$, then
\begin{equation}\label{eq:incidence}
 -\log\sigma(e,Q_j)\ge a_l+4\nu K .
\end{equation}
\end{proposition}

For a fixed horizontal interval we follow both the slope and the height of the line at the left endpoint as the slope cell is refined. At a depth in $\cG(f)$ two separated points in the rectangle force nearly $B$ bits of height information over the preceding $B$ depths. The slope still contributes the information it carries given the point. This extra contribution gives the term $4\nu K$.

\subsection{Slope and height}

With $s_i,x_j$ the left endpoints of $S_i,X_j$ define
\[
 Z_i=y-s_ix,\qquad W_j=y-S(x-x_j),\qquad h_{ij}=|S_i||X_j| .
\]
Thus $Z_i$ is a function of the point for fixed $S_i$, and $W_j$ is the height at $x_j$ of the line of slope $S$ through $P$. In units adapted to these cells we have
\begin{equation}\label{eq:height}
 a=\frac{S-s_i}{|S_i|},\quad b=\frac{x-x_j}{|X_j|},\quad
 z'=\frac{Z_i}{h_{ij}},\quad w'=\frac{W_j-s_i x_j}{h_{ij}}=z'-ab .
\end{equation}
For each $X_j$ we use one grid for $W_j$ at all slope depths, and for each $S_i$ one grid for $Z_i$ at all horizontal depths. With $c$ an even integer, $2\le c<B$, we take
\[
 H_*=2^{B+c/2}|S_0||X_0|.
\]
Each grid has an independent shift uniform on $[0,H_*)$, the same at all widths $2^{-k}H_*$, $k=0,1,\ldots$. Thus the cells are nested and \eqref{eq:shift} holds at every such width. We write $[v]_t$ for the cell of width $t$ containing $v$ and put
\[
 h=2^B h_{ij},\qquad \Theta=[W_j]_h,\qquad \Omega=[Z_i]_h .
\]
In the units of \eqref{eq:height} these cells have length $2^B$. For an integer $r\ge1$ hats denote cells of width $2^{-r}$ in local units. Thus $\widehat a=S_{i+r}$, $\widehat b=X_{j+r}$, and $\widehat{w'},\widehat{z'}$ are the refinements of $\Theta,\Omega$ in the same grids to width $2^{-r}h_{ij}$ in the original units.

All laws in the following display are conditional on $S_i,X_j$. For a fine horizontal cell $Y'$ within $X_j$ and a value of $\Theta$ of positive joint mass, define
\begin{align}
 \Xi(\Theta,Y')={}&
 \DKL\big(\cL(\widehat a,\widehat{w'}\mid\Theta,Y')\ \|\ \cL(\widehat a,\widehat{w'}\mid\Theta)\big)\notag\\
 &+\E\left[\DKL\big(\cL(\widehat a\mid\Omega,\widehat b,\widehat{z'})\
                   \|\ \cL(\widehat a\mid\Omega)\big)\mid\Theta,Y'\right].
 \label{eq:divergences}
\end{align}
Here $\DKL$ is relative entropy in bits, and $\Omega$ in the expectation is the cell of the random sample. The first term measures how the joint law of slope and intercept changes when the horizontal cell is refined. The second measures how much more the point reveals about the slope.

\begin{lemma}\label[lemma]{lem:covariance}
For each even integer $c\ge2$, $0<\varepsilon_0<1/2$, $\omega>0$ and sufficiently large $B$ there are an integer $r\ge1$ and $\chi>0$ with the following property. Suppose that $W_j(f)$ and $Z_i(f)$ are at distance at least $\varepsilon_0 h$ from the boundaries of $\Theta(f)$ and $\Omega(f)$, respectively. Given $S_i,X_j,\Omega(f)$, suppose the law of $a$ assigns probability at least $\omega$ to each of $E_-,E_+$. If two fine horizontal cells $Y'_1,Y'_2$ at distance at least $\kappa/2$ in local units satisfy $\Xi(\Theta(f),Y'_k)\le\chi$ for $k=1,2$, then
\begin{equation}\label{eq:local-bound}
 \Pr_\sigma\{|w'-w'(f)|\le2^c\mid S_i,X_j,\Theta(f)\}\le C_0\,2^{-B},
\end{equation}
where $C_0$ is independent of $B$.
\end{lemma}

\begin{proof}
We translate both heights so that $w'(f)=0$. Write $\pi$ for the law of $(a,w')$ given $\Theta(f)$, and $\rho$ for that of $a$ given $\Omega(f)$, still conditioning on $S_i,X_j$. Put $\bar a=\E_\rho a$ and choose $b_k$ in the two horizontal cells, ordered so that $\Delta=b_1-b_2\ge\kappa/2$. Let $\sigma_k$ be the law of $z'$ given $\Theta(f),Y'_k$.

To localize the covariance identity of \Cref{sec:outline}, we replace height by the continuous function $\phi$ equal to the identity on $[-t,t]$, zero outside $[-R_0,R_0]$ and linear in between, where $t=2^c+3$ and $R_0=\varepsilon_0 2^B/4>2t+4$. For $k=1,2$ we have
\begin{equation}\label{eq:compare}
 \E_\pi[(a-\bar a)\phi(w'+ab_1)]
 =\int\operatorname{Cov}_\rho\big(a,\phi(z'+a(b_1-b_k))\big)\,d\sigma_k(z')
 +O_c(\sqrt\chi+2^{-r}).
\end{equation}
Indeed, replacing the variables by representatives of their fine cells changes the expectation by $O_c(2^{-r})$, since the integrand is bounded and Lipschitz with constants depending only on $c$. Conditioning also on $Y'_k$ changes it by $O_c(\sqrt\chi)$, using the first divergence in \eqref{eq:divergences} and Pinsker's inequality~\cite[Lemma~11.6.1]{CT06}. On $Y'_k$ we have $w'+ab_1=z'+a(b_1-b_k)+O(2^{-r})$.

Every contributing fine cell of $z'$ lies in $|z'|\le R_0+3$. Throughout it, membership in $\Omega(f)$ and $\Theta(f)$ is automatic since $|z'-w'|\le1$, $|z'(f)|\le1$ and both distances to the cell boundaries at $f$ are at least $4R_0$ in local units. On these cells conditioning on $\Theta(f)$ adds nothing once $\widehat b,\widehat{z'}$ are given. By the second divergence, Pinsker's inequality and Cauchy--Schwarz, replacing the conditional slope law by $\rho$ changes the integral by $O_c(\sqrt\chi+2^{-r})$. This proves \eqref{eq:compare}.

For $k=1$ the covariance vanishes. For $k=2$ it is $\Delta\operatorname{Var}_\rho(a)$ on $|z'|\le t-1$. Elsewhere it is at least $-t\Delta\operatorname{Var}_\rho(a)/(R_0-t)$ by Chebyshev's association inequality~\cite[Lemma~22.12]{LP17}, since $\phi(u)+tu/(R_0-t)$ is nondecreasing. As $\operatorname{Var}_\rho(a)\ge4\omega^2\gamma^2$, subtraction gives
\[
 \sigma_2\{|z'|\le t-1\}
 \le\frac{t}{R_0-t}+O_c\left(\frac{\sqrt\chi+2^{-r}}{\kappa\omega^2\gamma^2}\right).
\]
Every fine cell meeting $|w'|\le2^c$ implies $|z'|\le t-1$. The first divergence transfers this bound to $\pi$ with error $O(\sqrt\chi)$. Taking $\sqrt\chi+2^{-r}\le\kappa\omega^2\gamma^2/R_0$ proves \eqref{eq:local-bound}.
\end{proof}

\Needspace{9\baselineskip}
\subsection{Conditional distributions at different scales}\label{sec:nested}

Write $\Xi_{ij}(f)=\Xi(\Theta(f),X_{j+r}(f))$. For fixed height grids we first estimate the number of failures of the divergence bounds. For the mass threshold in \eqref{eq:incidence} put $M_1=\Lambda+4\nu$. We have
\begin{equation}\label{eq:mutual}
 \E_\sigma \sum_{i:\ S_i\ \mathrm{balanced}}\ \sum_{j:\ \sigma(X_{j+r})\ge2^{-M_1 K}}\Xi_{ij}(f)
 \le (B+r)r(M_1+1)K .
\end{equation}

We use the chain rules for relative entropy and mutual information~\cite[Theorems~2.5.2 and~2.5.3]{CT06} in residue classes as in~\cite[proof of Lemma~3.4]{Hoc14}. Along nested partitions, divergences of refinements $B+r$ steps ahead, averaged under the first law, sum to at most $B+r$ times its divergence from the second law. The corresponding sum of conditional mutual informations with a fixed variable is bounded by $B+r$ times its entropy.

For the first term of \eqref{eq:divergences} we compare $\sigma$ conditioned on a fixed descendant $X_{j+r}$ with $\sigma$ conditioned on $X_j$. The partitions $(S_i,\Theta)$ are nested in $i$ and $B+r$ steps later determine $\widehat a,\widehat{w'}$. Thus the sum over all $i$ of the first term, averaged within the descendant, is at most
\[
 (B+r)\DKL\big(\sigma(\cdot\mid X_{j+r})\ \|\ \sigma(\cdot\mid X_j)\big)
   =(B+r)\log\frac{\sigma(X_j)}{\sigma(X_{j+r})}.
\]
Along any path, summing these logarithms over $j$ with $\sigma(X_{j+r})\ge2^{-M_1 K}$ gives at most $rM_1 K$ by telescoping. For the second term, averaging over $\Theta,\widehat b$ at fixed $S_i$ gives the conditional mutual information
\[
 I_\sigma(S_{i+r}\,;\,X_{j+r},\widehat{z'}\mid X_j,\Omega,S_i).
\]
The partitions $(X_j,\Omega)$ are nested in $j$ and after $B+r$ steps determine $X_{j+r},\widehat{z'}$. The sum over all $j$ is at most $(B+r)r$ within $S_i$. The masses of balanced cells sum to at most $K$, proving \eqref{eq:mutual}.

The remaining estimates compare conditioning on a spatial cell with conditioning on the point itself. Fix a balanced cell $S_u$. For a slope event $V$ and $\zeta>0$ with $\zeta|X_0|=2^{-k}H_*$ for some integer $k\ge0$, put
\[
 p_j(V)=\sigma(V\mid S_u,X_j,[Z_u]_{\zeta|X_j|}),\qquad
 p_\infty(V)=\sigma(V\mid S_u,P).
\]
The nested partitions separate the points of the finite support. Under $\sigma$ given $S_u$, Doob's inequalities~\cite[Theorems~4.4.2 and 4.4.4]{Dur19} for $1-p_j$ and for $p_j$ with exponent $1+1/B$ give, for $0<\omega<\alpha$,
\begin{align}
 \Pr\{\inf_j p_j(V)<\omega,\ p_\infty(V)\ge\alpha\}
 &\le \omega/\alpha ,\notag\\
 \E\sum_{V\in\cV}\sup_j p_j(V)
 &\le (B+1)\sum_{V\in\cV}\sigma(V\mid S_u)^{B/(B+1)}
 \le 2(B+1),\label{eq:doob}
\end{align}
where $\cV$ is a partition into at most $2^B$ slope cells. In the first bound the integral of $p_\infty$ over $\{\inf_j p_j<\omega\}$ is at most $\omega$ times the probability of this event. The second uses $p_\infty\le1$ and H\"older's inequality.

\begin{lemma}\label[lemma]{lem:conditioning}
For every choice of the height grids and every $0<\omega<\alpha$, there are sets of slope depths $\mathcal B_1(f),\mathcal B_2(f)$ with
\[
 \E_\sigma|\mathcal B_1(f)|\le 2K\omega/\alpha,\qquad
 \E_\sigma|\mathcal B_2(f)|\ll KB^{-8},
\]
such that for each $f$ in the support of $\sigma$ both assertions hold simultaneously for all $j\ge0$.

\textup{(i)} At every depth $i\in\cG(f)\setminus\mathcal B_1(f)$ in the segment, the conditional law of $a$ given $S_i,X_j,\Omega$ assigns probability at least $\omega$ to each of $E_-,E_+$.

\textup{(ii)} Suppose $B\le i\le\bar n$ and $[i-B,i)$ contains a balanced split. For the first such depth $u$, put $G_{ij}=(S_u,X_j,[Z_u]_{2^{c/2}h})$. If $i\notin\mathcal B_2(f)$, then
\begin{equation}\label{eq:martingale}
 -\log\sigma(S_i\mid G_{ij})
 \ge-\log\sigma(S_i\mid P,S_u)-10\log B .
\end{equation}
\end{lemma}

\begin{proof}
Each exceptional set consists of the depths where the corresponding conclusion fails for some $j$. For \textup{(i)} we take $u=i$, $\zeta=2^B|S_i|$ and the events $a\in E_-$ and $a\in E_+$. At a depth in $\cG(f)$ both limiting probabilities are at least $\alpha$ by \eqref{eq:history}. Given a balanced cell, the first bound in \eqref{eq:doob} gives a probability of failure at most $2\omega/\alpha$. The masses of these cells sum to at most $K$.

For a fixed balanced cell $S_u$, its split can be the first in $[i-B,i)$ only when $u<i\le u+B$. With $\zeta=2^{B+c/2}|S_i|$ the width in $G_{ij}$ is $2^{-i-j}H_*$, including when $j=0$. Given $P,S_u$, all $p_j(V)$ are fixed and the depth-$i$ descendant $V$ is sampled with probability $p_\infty(V)$. Failure of \eqref{eq:martingale} for some $j$ requires $p_\infty(V)<B^{-10}\sup_j p_j(V)$. Summing over such $V$ bounds the probability of failure by $B^{-10}\sum_V\sup_j p_j(V)$. Its mean given $S_u$ is at most $2(B+1)B^{-10}$ by \eqref{eq:doob}. Summing over $i$ and the balanced cells gives $\E_\sigma|\mathcal B_2(f)|\le 2KB(B+1)B^{-10}$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Information in a rectangle}

\begin{proof}[Proof of \Cref{prop:incidence}]
For fixed $j$ the events
\[
 F_i=(X_j,S_i,[W_j]_{2^c h_{ij}}),\qquad f_i=-\log\sigma(F_i)
\]
are nested in $i$. We first show how a depth $i\in\cG(f)$ with $i\ge B$ can give the increment
\begin{equation}\label{eq:increment}
 f_i-f_{i-B}\ge B-\log C_0-10\log B+c_*|\cG(f)\cap[i-B,i)|.
\end{equation}
Whenever \Cref{lem:covariance} applies, $F_i$ has conditional probability at most $C_0 2^{-B}$ in $(S_i,X_j,\Theta)$, since $c<B$. If the preceding balanced split $u$ exists and the shifts satisfy
\begin{equation}\label{eq:nested}
 (S_i,X_j,\Theta)\subset G_{ij}\subset F_{i-B},
\end{equation}
this gives $f_i-f_{i-B}\ge B-\log C_0-\log\sigma(S_i\mid G_{ij})$. Given $P,S_u$, each depth in $\cG(f)\cap[i-B,i)$ contributes at least $c_*$ bits to $-\log\sigma(S_i\mid P,S_u)$ by \eqref{eq:history}. For $i\notin\mathcal B_2(f)$, \Cref{lem:conditioning}\textup{(ii)} now gives \eqref{eq:increment}. Without such a $u$, the count is zero and $(S_i,X_j,\Theta)\subset F_{i-B}$ by nesting.

The inclusions \eqref{eq:nested} fail with probability $O(2^{-c/2})$ for each fixed $f,i,j$. By \eqref{eq:height}, $|W_j-s_ux_j-Z_u|\le |S_u||X_j|\le h$ within $S_u,X_j$. The first inclusion follows if $Z_u(f)$ is more than $3h$ from its boundary in $G_{ij}$, and the second if $W_j(f)$ is more than $(2^{c/2}+2)h$ from its boundary in $F_{i-B}$. Both probabilities follow from \eqref{eq:shift}.

We choose $\eta_0>0$ with $(\Lambda+c_*)\eta_0<\nu$. For small $\varepsilon_0,\omega$, large even $c$, and then large $B$, we choose $r,\chi$ as in \Cref{lem:covariance}, with $2^{1-r}<\kappa/2$. Write $\E_{\rm grid}$ for the average over height grids. Let $\cE$ consist of the pairs $f$ with $\E_{\rm grid}|\mathcal B_1(f)\cup\mathcal B_2(f)|>\eta_0K/16$. By \Cref{lem:conditioning} and Markov's inequality, $\sigma(\cE)\le\epsilon$ for small $\omega$ and large $B$.

For $\sigma(X_j)\ge2^{-M_1 K}$ put $j$ in $\cX(f)$ if $\sigma(X_{j+r})<2^{-M_1 K}$ or if
\[
 \E_{\rm grid}\#\{i:S_i\text{ balanced and }\Xi_{ij}(f)>\chi\}>\eta_0 K/16 .
\]
The first condition holds at most $r$ times on each path. By \eqref{eq:mutual} the expected number of depths satisfying the second is at most $16(B+r)r(M_1+1)/(\chi\eta_0)$, proving \eqref{eq:exception}.

For $f,f',j$ as in the proposition we may assume $\sigma(X_j)\ge2^{-M_1 K}$, since otherwise \eqref{eq:incidence} follows from $a_l\le\Lambda K$. All pairs in $(e,Q_j)$ share the slope cells through depth $\bar n$. Their values of $Z_{\bar n}$ differ by at most $A h_{\bar n j}$, so their $W_j$ differ by at most $(A+2)h_{\bar n j}$ by \eqref{eq:height}. For $i\le\bar n$ this is less than $\varepsilon_0 h$ when $\varepsilon_0 2^B>A+2$. Hence if $W_j(f)$ is at least $\varepsilon_0 h$ from the boundary of $\Theta(f)$, the two pairs share $\Theta$. Their fine horizontal cells are separated by at least $\kappa/2$ in local units.

Among the depths in $\cG(f)$ in this segment, the estimates defining $\cE$ at $f$ and $\cX$ at $f,f'$ exclude at most $3\eta_0 K/16$ depths on average over the grids. At each remaining depth, \Cref{lem:conditioning}\textup{(i)} gives the two slope probabilities required by \Cref{lem:covariance}. If the pairs share $\Theta$, the bounds on $\Xi$ apply to both fine cells. By \eqref{eq:shift}, the mean number of depths at which either $W_j(f)$ or $Z_i(f)$ is within $\varepsilon_0 h$ of its cell boundary is at most $4\varepsilon_0 K$. Including failures of \eqref{eq:nested} and the first $B$ depths, the expected number of depths where \eqref{eq:increment} can fail is at most
\[
 3\eta_0 K/16+4\varepsilon_0 K+O(2^{-c/2})K+B<\eta_0 K/2.
\]
The bound on the variation of $W_j$ also gives $(e,Q_j)\subset F_{\bar n}$ except with probability at most $2(A+2)2^{-c}<1/4$. By Markov's inequality some choice of grids gives this inclusion and \eqref{eq:increment} at all but $\eta_0 K$ of the indicated depths.

Starting with the last such $i$, we take $[i-B,i)$ and repeat with the last available position strictly before $i-B$. The $n_B$ disjoint blocks leave $n_u\le\eta_0K+n_B$ depths in $\cG(f)$ uncovered, including the right endpoints of the blocks. Monotonicity of $f_i$ gives
\[
 -\log\sigma(e,Q_j)\ge f_{\bar n}\ge
 n_B(B-\log C_0-10\log B)+c_*(gK-n_u).
\]
If $f_{\bar n}<M_1K$, each block contributes at least $B/2$, so $n_B\le2M_1K/B$. Subtracting \eqref{eq:cover} yields
\[
 f_{\bar n}-a_l\ge 7\nu K-(\Lambda+c_*)\eta_0K
 -n_B(\Lambda+c_*+\log C_0+14\log B)\ge4\nu K
\]
for large $B$. This proves \eqref{eq:incidence} in either case.
\end{proof}

\begin{proof}[Proof of \Cref{thm:packing}]
We finish by showing that $\cH=o(W_*)$. On $G$ the horizontal information in the segment is at most $CD$. Thus an event independent of the current $D$ contributes at most $C\bar D$ times its probability in expectation. In particular we may discard the choices with
\[
 -\log\sigma(e)>a_l+\nu K .
\]
Since $-\log\sigma(e)$ is $\tilde a_l+v_l$ plus the information of one bit, \eqref{eq:parameters} bounds the expected number discarded by $O_C(W_*/K)$. Their contribution is $o(W_*)$ since $\bar D/K\le\delta$. Splits with the sample within $\kappa|X_j|$ of the horizontal midpoint contribute $O(C\kappa\log(2/\kappa))W_*$ by \eqref{eq:grid} with cap $CD$.

At the remaining splits on $G$, the parent has mass greater than $2^{-D}$ under $\sigma_e$, so
\begin{equation}\label{eq:rectangle}
 -\log\sigma(e,Q_j)<a_l+\nu K+D\le a_l+2\nu K .
\end{equation}
Given the preceding outcomes, the pairs in $\cE$ of \Cref{prop:incidence} contribute at most $C\bar D\epsilon$ in expectation. For fixed $f,j$ and grids, $u_j$ can contribute only for $D\ge u_j/C$, so \eqref{eq:thresholds} bounds its mean contribution by
\[
 \sum_{h:D_h\ge u_j/C}\frac{u_j}{ZD_h}\le 2C/Z .
\]
By \eqref{eq:exception} the depths $j\in\cX(f)$ therefore contribute at most $2CC_B/Z$ in conditional expectation.

We group the remaining samples by $e,Q_j$ and horizontal half. Every pair $f'$ in the opposite half of the same event is separated from such a sample by at least $\kappa|X_j|$. Thus \eqref{eq:rectangle} and \Cref{prop:incidence} force $j\in\cX(f')$. If $p_x$ is the chosen half's conditional probability in $(e,Q_j)$, its whole contribution is at most
\[
 \sigma(e,Q_j)p_x\log(1/p_x)\le \sigma(e,Q_j)(1-p_x)/\ln 2 .
\]
At fixed $j$ the opposite halves are disjoint, so \eqref{eq:exception} bounds the sum over $j$ by $C_B/\ln 2$.

Summing over the $O(\cN)$ segments and dividing by $W_*$ gives
\[
 \frac{\cH}{W_*}\ll_C \kappa\log(2/\kappa)+\epsilon+\frac{C_B}R+\frac{C_B}{\bar D}+o(1).
\]
In the order \eqref{eq:hierarchy} the upper limit is $O_C(\epsilon)$ for every $\epsilon>0$. This contradicts \Cref{prop:lower}, so $d=1$. Now \Cref{lem:submult} gives $A(m)=m^{-1+o(1)}$, proving the packing theorem and completing the proofs of \Cref{thm:main,thm:ksets}.
\end{proof}

\section{Open questions}\label{sec:questions}

By T\'oth's lower bound and \Cref{thm:main}, $\sqrt{\log n}\ll\log(h(n)/n)=o(\log n)$.

\begin{question}
Is $h(n)=n\exp(O(\sqrt{\log n}))$?
\end{question}

For odd $n$, a halving plane contains three points and leaves $(n-3)/2$ on each side. Sharir, Smorodinsky and Tardos~\cite[Theorem~1.1 and p.~202]{SST01} proved the bounds $O(n^{5/2})$ for halving planes and $O(nk^{3/2})$ for $k$-sets in $\R^3$. T\'oth's lower bound of $n^2\exp(\Omega(\sqrt{\log n}))$ halving planes~\cite[Theorem~3]{Tot01} matches the exponent predicted by Mulmuley's conjecture.

\begin{question}\label[question]{q:3d}
Do $n$ points in general position in $\R^3$ determine at most $n^{2+o(1)}$ halving planes?
\end{question}

In a half-period of a simple allowable sequence each pair of symbols is interchanged exactly once by an adjacent transposition~\cite{GP80,GP93}. Counting the middle transpositions extends the halving line problem to arrangements of pseudolines.

\begin{question}
For even $n$, does every half-period of a simple allowable sequence on $n$ elements contain at most $n^{1+o(1)}$ transpositions at positions $n/2$ and $n/2+1$?
\end{question}

\subsection*{AI Declaration}
The proof was discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\begingroup
\small
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliography{#1}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}\interlinepenalty=10000\relax}
\bibliographystyle{alpha}
\bibliography{halving_lines}
\endgroup

\end{document}